\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm}
\usepackage[a4paper,margin=27mm,top=26mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{blueink}{RGB}{17,74,108}
\usepackage[colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=blueink,
 pdfauthor={Marco Barchiesi},
 pdftitle={A gap between the local and global constants in the quantitative Euclidean isoperimetric inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem*{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\1}{\mathbf{1}}
\newcommand{\Sph}{\mathbb S^{n-1}}
\newcommand{\A}{\mathcal A}
\newcommand{\om}{\omega_n}
\newcommand{\trid}{\mathbin{\triangle}}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Hone}{\mathcal H_1}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\dm}{\,d\sigma}

\title[A gap between local and global isoperimetric constants]{A gap between the local and global constants\\ in the quantitative Euclidean isoperimetric inequality}
\author{Marco Barchiesi}
\date{3 January 2027}
\begin{document}
% amsart prints the abstract as part of \maketitle.
\AddToHookNext{cmd/@setabstract/before}{%
  \begingroup
  \normalfont\Small
  \leftskip=3pc \rightskip=3pc
  \vspace{.8\baselineskip}
  \noindent\hspace*{0pt}\mbox{\scshape AI statement.}\hspace{\labelsep}%
  GPT-6.3 Astra was used to develop the arguments, prepare the original
  draft and implement and test the rational computations.  \par
  \endgroup
}
\begin{abstract}
We compare the best constant in the quantitative Euclidean
isoperimetric inequality with the limiting quotient at the ball.
In the normalization $n\delta/\A^2$ the local constant exceeds the
global one by more than $1/75$ in every dimension, and the global
infimum is attained. We express the local constant as the infimum
of a quotient on the sphere. In dimensions three and higher we obtain
the gap by comparison with the convex hull of two balls.
As the dimension tends to infinity,
the local constant converges to the value of a Gaussian variational
problem involving all noise correlations. We place this value between
$0.7003$ and $0.747101$ and show that the lower limit of the gap
exceeds $1/5$.
\end{abstract}
\maketitle

\section{Local and global constants}

Let $B$ be the open unit ball in $\R^n$, $n\ge2$, and write
$\om=|B|$. By rescaling we may assume that $|E|=\om$. We use De Giorgi
perimeter and set
\[
 \delta(E)=\frac{P(E)}{n\om}-1,\qquad
 \A(E)=\min_{y\in\R^n}\frac{|E\trid(y+B)|}{\om},\qquad
 R_n(E)=\frac{n\delta(E)}{\A(E)^2}\quad(\A(E)>0).
\]
The global constant $C_n:=\inf_{\A(E)>0}R_n(E)$ is positive by the
sharp quantitative inequality of Fusco, Maggi and Pratelli \cite{FuMP}.
What prevents a minimizing sequence from converging, after translations,
to a ball?
In the plane, two equal disks sufficiently far apart give
$R_2=2(\sqrt2-1)$, strictly below the sharp small-asymmetry coefficient
$\pi/[4(4-\pi)]$ of Cicalese and Leonardi \cite[Theorem~4.6]{CL}.
For $n\ge3$ we show that the quotient of the convex hull of two
equal balls lies strictly below the spectral bound for the local
constant.

To describe the quotient at the ball, let $\sigma$ be probability
surface measure on $\Sph$ and write $d=n-1$. Denote by $\mathcal H_j$
the spherical harmonics of degree $j$, so that
$\Hone=\{\theta\mapsto b\cdot\theta:b\in\R^n\}$. For $u\in H^1(\Sph)$ set
\[
 L(u)=\inf_{\ell\in\Hone}\|u-\ell\|_1,\qquad
 \Q(u)=\int_{\Sph}(|\nabla u|^2-d u^2)\,d\sigma,\qquad
 K_n=\inf_{\substack{u\perp1,\Hone\\u\ne0}}\frac{\Q(u)}{2nL(u)^2}.
\]
The distance $L$ accounts for the translation of the comparison ball.
Removing first harmonics changes neither $L$ nor $\Q$.

\begin{theorem}[Uniform gap and attainment]\label{main}
For every $n\ge2$,
\begin{equation}\label{gap}
 C_n+\frac1{75}<K_n=\liminf_{0<\A(E)\to0}R_n(E).
\end{equation}
The infimum $C_n$ is attained by a set of positive asymmetry.
For $n\ge3$ we have, more precisely,
\[
 C_n+\frac1{75}<\frac{n+1}{2n}\le K_n .
\]
\end{theorem}

The identification of $K_n$ is a fixed-dimensional argument.
The selection principle of Cicalese and Leonardi \cite{CL} reduces
the lower limit to nearly spherical sets. Once the strict gap in
\eqref{gap} is known, their existence theorem \cite{CL2} applies on a
class with asymmetry bounded away from zero. The cutoff in this
argument may depend on $n$.

\subsection{A Gaussian problem}
For a set $G\subset\R^k$ and $0\le r\le1$ let
$\operatorname{Stab}_r(G)=\mathbb P(X\in G,\ rX+\sqrt{1-r^2}W\in G)$,
where $X,W$ are independent with standard Gaussian law $\gamma_k$.

\begin{theorem}[Large-dimensional limit]\label{glimit}
As $n\to\infty$, $K_n\to K_\gamma$, where
\begin{equation}\label{noise}
 \frac1{2K_\gamma}=
 4\sup_{\substack{k\ge1,\ G\subset\R^k\ {\rm measurable}\\
                 \int_G x\,d\gamma_k=0}}
 \int_0^1\frac{\operatorname{Stab}_r(G)-\gamma_k(G)^2}{r^2}\,dr .
\end{equation}
With $\Lambda=\int_0^1(1-t^4)^{-1/2}\,dt$ we have
\begin{equation}\label{gamma}
 0.7003<K_\gamma\le\frac{\pi}{8\Lambda-2\pi}
      =0.7471008564\ldots .
\end{equation}
\end{theorem}

\begin{corollary}
The gap satisfies
\[
 \liminf_{n\to\infty}(K_n-C_n)\ge K_\gamma-\frac12+\frac1{75}>\frac15 .
\]
\end{corollary}
\begin{proof}
Theorem~\ref{main} gives $\limsup_{n\to\infty} C_n\le1/2-1/75$.
Now apply Theorem~\ref{glimit}.
\end{proof}

A single set is tested at all correlations in \eqref{noise}. Its
Gaussian measure is free, and vanishing first moment is weaker than
central symmetry. This differs from the fixed-mass symmetric noise
problem studied, for instance, in \cite{Hei}. The upper bound comes
from high-dimensional balls. For the numerical lower bound in \eqref{gamma} we use Galatan's
squared-excess comparison \cite{G} for a polynomial of Hermite degree
two. The last inequality in the corollary also uses this bound.

\subsection{Order of proof}
In Section~\ref{local} we identify the local constant by expanding
both the perimeter and the distance to the nearest ball.
In Section~\ref{hull} we estimate the quotient of the convex hull
and prove Theorem~\ref{main}. Section~\ref{gauss} is devoted to
Theorem~\ref{glimit}.

\section{The coefficient at the ball}\label{local}

Throughout this section $n$ is fixed. Denote by $E_u$ the set
bounded by the radial graph $1+u$ over $\Sph$ and put
$m(G)=|G|/\om$.

\subsection{Nearly spherical sets}
If $m(E_u)=1$ and $u\to0$ in $C^1(\Sph)$, then
\begin{equation}\label{expansions}
 n\delta(E_u)=\frac n2\Q(u)+o(\|u\|_{H^1}^2),\qquad
 \A(E_u)=nL(u)+O_n(\|u\|_2^2).
\end{equation}
For the first expansion, going back to Fuglede \cite{Fug}, the
volume constraint $\int(1+u)^n\dm=1$ gives
\[
 \int u\dm=-\frac d2\int u^2\dm+O_n(\|u\|_\infty\|u\|_2^2).
\]
Substitution into the Taylor expansion of
\[
 \frac{P(E_u)}{n\om}
 =\int(1+u)^d\sqrt{1+\frac{|\nabla u|^2}{(1+u)^2}}\dm
\]
gives the first formula, with error $O_n(\|u\|_{C^1}\|u\|_{H^1}^2)$.

For the second, an optimal center $y$ satisfies
\[
 m(B\trid(y+B))\le2m(E_u\trid B)\le C(n)\|u\|_1 .
\]
Slicing parallel to $y$ bounds the left side from below by
$c(n)\min\{|y|,1\}$. Thus $|y|\le C(n)\|u\|_1$. The same bound
holds for any $b$ minimizing $\|u-b\cdot\theta\|_1$, since
$\|b\cdot\theta\|_1\le2\|u\|_1$. For $z=y$ or $z=b$ the radial
function of $z+B$ is $1+z\cdot\theta+O(|z|^2)$, uniformly in $\theta$.
Integrating the absolute difference of the $n$th powers of the radii gives
\[
 m(E_u\trid(z+B))=n\|u-z\cdot\theta\|_1+O_n(\|u\|_2^2).
\]
Taking $z=y$ gives the lower bound for $\A(E_u)$ in \eqref{expansions},
and $z=b$ gives the upper bound.

\subsection{The limiting quotient}
Take a nonzero smooth $v\perp1,\Hone$ and set
\[
 1+u_s=\frac{1+sv}{\big(\int(1+sv)^n\dm\big)^{1/n}}
       =1+sv+O_{n,v}(s^2)\quad\text{in }C^1 .
\]
By \eqref{expansions}, $R_n(E_{u_s})\to\Q(v)/(2nL(v)^2)$ as
$s\to0$. Smooth density gives the upper bound $K_n$ for the
lower limit in \eqref{gap}.

For the reverse inequality, translate each set to an optimal
Fraenkel center. Then $\A(E)\to0$ amounts to convergence in measure
to $B$. Thus the lower limit in \eqref{gap} is $n$ times the relaxed
quotient at $B$ in \cite[(16)]{CL}. By the selection principle
\cite[Theorem~3.2]{CL} it is realized along a sequence $E_u$ with
$\A(E_u)>0$ and $u\to0$ in $C^1$.

We may place the barycenter at the origin. Indeed, the barycenters
$t$ tend to zero and the maps
$\theta\mapsto((1+u)\theta-t)/|(1+u)\theta-t|$ tend to the identity
in $C^1$. They are therefore diffeomorphisms for all sufficiently
large indices, and the translated profiles still tend to zero in $C^1$.
Keeping the notation $u$, we have
\[
 \int(1+u)^n\dm=1,\qquad
 \int\theta(1+u)^{n+1}\dm=0 .
\]
Expansion gives $\|u_0+u_1\|_{H^1}\le C(n)\|u\|_2^2$ for the
constant and linear projections of $u$. Put $v=u-u_0-u_1$.
Since the first eigenvalue above the linear modes is $2n$,
$\Q(v)\ge(n+1)\|v\|_2^2$ and $\Q(v)$ controls $\|v\|_{H^1}^2$.
In particular $K_n\ge(n+1)/(2n)$, since $L(v)\le\|v\|_2$.
The bound on $u_0+u_1$ gives
$\|u\|_{H^1}^2\le C(n)\Q(v)+C(n)\|u\|_2^4$.
Absorbing the last term yields $\|u\|_{H^1}^2\le C(n)\Q(v)$.
Hence \eqref{expansions} yields
\[
 n\delta(E_u)=\frac n2\Q(v)+o(\Q(v)),\qquad
 \A(E_u)\le nL(v)+O_n(\Q(v))
 \le\sqrt{\frac{n\Q(v)}{2K_n}}+O_n(\Q(v)).
\]
Here we used $\Q(u)=\Q(v)-d\|u_0\|_2^2$ and
$|L(u)-L(v)|\le\|u_0\|_1$. Since $\A(E_u)>0$, we have $u\ne0$
and hence $\Q(v)>0$ by the estimate on $\|u\|_{H^1}$. Dividing
the second estimate by $\sqrt{\Q(v)}$ and using the first proves
the lower bound $K_n$.

\subsection{Duality and the planar constant}
Let $f_j$ be the orthogonal projection of $f$ onto $\mathcal H_j$.

By Hahn--Banach duality, $L(v)$ is the supremum of $\int fv\dm$ over
$|f|\le1$, $f_1=0$. Taking the supremum in $v$ by weighted Cauchy--Schwarz
and truncating the harmonic series gives
\begin{equation}\label{dual}
 \frac1{2K_n}=\sup_{|f|\le1,\ f_1=0}\sum_{j\ge2}w_jm_j,\qquad
 w_j=\frac{n}{(j-1)(n+j-1)},\qquad m_j=\|f_j\|_2^2 .
\end{equation}
Indeed the eigenvalue in $\Q$ is
$D_j=j(j+n-2)-(n-1)=(j-1)(n+j-1)$.
For fixed $f$ the supremum of $(\int fv\dm)^2/\Q(v)$ is
$\sum_{j\ge2}m_j/D_j$, as seen by testing with
$\sum_{j=2}^N f_j/D_j$ and letting $N\to\infty$.

In dimension two the exact value is $K_2=\pi/[4(4-\pi)]$ by
\cite[Theorem~4.6]{CL} and the matching upper bound. In fact, for
$f(\theta)=\operatorname{sign}(\cos 2\theta)$ the nonzero masses
are $m_{2j}=8/(\pi^2j^2)$ for positive odd $j$. Thus \eqref{dual} gives
\[
 \frac1{2K_2}\ge 2\sum_{j\text{ odd}}\frac{8}{\pi^2 j^2(4j^2-1)}
 =2(4/\pi-1).
\]
Here one uses $1/(j^2(4j^2-1))=4/(4j^2-1)-1/j^2$ and the alternating
series for $\pi/4$.

\section{The convex hull of two balls}\label{hull}

\subsection{The competitor}
Let $n\ge3$, $c_n=\omega_{n-1}/\om$ and $t=1/n$. For $V>1$ set
\[
 H=B+[-\ell,\ell]e_1,\qquad 2\ell c_n=V-1,\qquad R=V^t,\qquad E=R^{-1}H .
\]
Thus $H$ is the convex hull of the two unit balls centered at
$\pm\ell e_1$. Its cylindrical part and the two hemispheres give
\[
 |H|=V\om,\qquad P(H)=\big(n+(n-1)(V-1)\big)\om .
\]
The ball $RB$ has maximal intersection with $H$ among its translates.
Indeed, $H\cap(z+RB)$ and $H\cap(-z+RB)$ have the same volume and
their Minkowski average is contained in $H\cap RB$. The claim follows
by the Brunn--Minkowski inequality. Hence $|E|=\om$ and
\begin{equation}\label{hullquant}
 n\delta(E)=\frac{V^t-1}{t}-(V-1)V^{t-1},\qquad
 \A(E)=\frac{2|RB\setminus H|}{|RB|}.
\end{equation}

Write $x=(x_1,x')$. The part of $RB$ with $|x'|>1$ lies outside $H$.
For $n=3$ take $R=3/2$. Then $\ell=19/12>R$, so this part accounts
for the whole difference up to a null set. Integrating in $x_1$ gives
$|RB\setminus H|=4\pi(R^2-1)^{3/2}/3$. Thus
\[
 3\delta(E)=\frac49,\qquad \A(E)^2=\frac{500}{729},\qquad
 R_3(E)=\frac{81}{125}<\frac23-\frac1{75}.
\]

\subsection{The comparison in higher dimensions}
For $n\ge4$ we take $V=4$ and put $b=\log 4$.
Let $X$ be a standard Gaussian vector in $\R^n$. Polar integration gives
\[
 \mu_n:=\E|X|=\sqrt2\,\frac{\Gamma((n+1)/2)}{\Gamma(n/2)},\qquad
 \mu_{n+2}=\frac{n+1}{n}\mu_n,\qquad
 \sqrt{2\pi}\,c_n=\mu_{n+1}.
\]
The ratio $\mu_n^2/(n-1/2)$ tends to one since $|X|^2/n\to1$ in
$L^2$. Replacing $n$ by $n+2$ multiplies the ratio by
$1-1/[n^2(2n+3)]$. Thus for all $n\ge2$,
\begin{equation}\label{radius}
 \mu_n^2>n-\tfrac12,\qquad 2\pi c_n^2>n+\tfrac12 .
\end{equation}

Integrating over $|x'|>1$ in \eqref{hullquant}, with $r=|x'|/R$
and then $r=e^{-ts}$, we obtain
\begin{align*}
 \A(E)&\ge4(n-1)c_n\int_{1/R}^1 r^{n-2}\sqrt{1-r^2}\,dr\\
 &=4(1-t)c_n\int_0^b e^{-s}\sqrt{e^{2ts}-1}\,ds .
\end{align*}
Since $e^{2v}-1\ge2ve^v$ for $v\ge0$, by \eqref{radius} we have
\[
 \A(E)\ge a(t):=\frac4{\sqrt\pi}(1-t)\sqrt{1+t/2}\,I(t),\qquad
 I(t)=\int_0^b\sqrt s\,e^{-(1-t/2)s}\,ds .
\]
The coefficient of $t^j$ in the power series of $n\delta(E)$ in
\eqref{hullquant} is $b^j(b/(j+1)-3/4)/j!$, negative for every
$j\ge1$. Keeping the terms through order two and using
$1.38629<b<1.38630$, we obtain
\[
 n\delta(E)\le N(t):=0.6363-0.075t-t^2/4 .
\]

Put $D(t)=(1+t)/2-1/75$. To prove $R_n(E)<D(t)$ it suffices to show
\[
 F(t):=\log\frac{D(t)a(t)^2}{N(t)}>0\qquad(0\le t\le1/4).
\]
We claim that $F$ is concave. Indeed, $(\log I)''$ is the variance
of $s/2$ under the probability measure with density
$\sqrt s\,e^{-(1-t/2)s}/I(t)$ on $[0,b]$. Since $|s/2-b/4|\le b/4$,
this variance is at most $b^2/16$. Moreover $N>0.6$ and $|N'|\le0.2$,
so $-(\log N)''=1/(2N)+(N'/N)^2<1$. By concavity of $\log D$ and
$\log(1+t/2)$ it follows that
\[
 F''(t)\le-\frac2{(1-t)^2}+\frac{b^2}8+1<0 .
\]
It thus suffices to check the endpoints. Put $q=1.38629$. Integrating
the Taylor lower bound of degree seven for $e^{-(1-t/2)s}$ on $[0,q]$
against $\sqrt s$ gives
\[
 I(t)>2q^{3/2}\sum_{j=0}^7\frac{[-(1-t/2)q]^j}{j!(2j+3)} .
\]
Squaring this positive lower bound and using $\pi<3.1416$ gives
$a(0)^2>1.308$ and $a(1/4)^2>0.987$. Hence
\[
 D(0)a(0)^2>0.6365>N(0),\qquad
 D(1/4)a(1/4)^2>0.603>N(1/4).
\]

\subsection{Proof of Theorem~\ref{main}}
For $n\ge3$ the preceding comparison and the spectral estimate in
Section~\ref{local} give $C_n+1/75<(n+1)/(2n)\le K_n$.
For $n=2$ take two disks of radius $1/\sqrt2$ with centers at distance
greater than four. A unit disk can contain either one and cannot meet
both. Hence $\A=1$ and
\[
 C_2\le2(\sqrt2-1)<\frac{\pi}{4(4-\pi)}-\frac1{75}=K_2-\frac1{75}.
\]

Fix $n$. By the identity proved in Section~\ref{local} and the
strict gap, we can choose $s_n\in(0,1)$ so that
\[
 0<\A(E)<s_n\quad\Longrightarrow\quad
 R_n(E)>C_n+1/150 .
\]
Every minimizing sequence for $C_n$ eventually belongs to the class
$\A(E)\ge s_n$, $|E|=\om$. By \cite[Theorem~3.1]{CL2}, applied with
$f=0$, $g(t)=t^2$ and $\alpha_0=s_n$, the quotient
$\delta(E)/\A(E)^2$ has a minimum on this class. Its value is
$C_n/n$. This proves Theorem~\ref{main}.\hfill$\square$

\section{The Gaussian limit}\label{gauss}
\subsection{Passage from the sphere}
For $U\in H^1(\gamma_k)$ put
\[
 L_\gamma(U)=\inf_{b\in\R^k}\int |U(x)-b\cdot x|\,d\gamma_k(x),\qquad
 \kappa=\inf_{k\ge1}\ \inf_{\substack{U\perp 1,x_1,\ldots,x_k\\U\ne 0}}
 \frac{\int(|\nabla U|^2-U^2)\,d\gamma_k}{2L_\gamma(U)^2}.
\]
We first show that $K_n\to\kappa$, then identify $\kappa$ with
$K_\gamma$ in \eqref{noise}.

For $0\ne u\in H^1(\Sph)$ with $u\perp1,\Hone$ take the homogeneous
extension $U(r\theta)=r\,u(\theta)$. Its Gaussian mean and first
moments vanish. Independence of radius and direction gives
\[
 L_\gamma(U)=\mu_n L(u),\qquad
 \int_{\R^n}(|\nabla U|^2-U^2)\,d\gamma_n=\Q(u).
\]
Indeed, $U(r\theta)-b\cdot(r\theta)=r(u(\theta)-b\cdot\theta)$,
while $|\nabla U|^2=u^2+|\nabla_{\Sph}u|^2$ and $\E|X|^2=n$ for
$X$ standard Gaussian in $\R^n$. For smooth $u$ the extension is
Lipschitz, and the general case follows by density in $H^1(\Sph)$.
Testing with $U$, taking the infimum over $u$ and using \eqref{radius}
gives
\[
 K_n\ge\frac{\mu_n^2}{n}\,\kappa
 \ge\left(1-\frac1{2n}\right)\kappa .
\]
In particular $\liminf_{n\to\infty}K_n\ge\kappa$.

Conversely, fix $k$ and a nonzero polynomial $U$ on $\R^k$ orthogonal to the
constant and linear functions. Test on $\Sph$ with
the projection of $u_n(\theta)=U(X_n)$, $X_n=\sqrt n(\theta_1,\ldots,\theta_k)$,
onto the orthogonal complement of the constants and first harmonics. The vector $X_n$
converges to $\gamma_k$ in law and in all polynomial moments, by the
Gaussian representation of a uniform direction and the sphere moment
formula. Also
\[
 \frac1n|\nabla_{\Sph}u_n|^2
 =|\nabla U(X_n)|^2-\frac1n(X_n\cdot\nabla U(X_n))^2 .
\]
The mean tends to zero, and linear terms affect neither quantity in the
quotient. For the distance, reflection of the remaining coordinates
eliminates their linear coefficients by convexity. Minimizers of
$\mathbb E|U(X_n)-b\cdot X_n|$ stay bounded since
$\mathbb E|b\cdot X_n|\ge c|b|$. Convergence is uniform for bounded $b$
by equicontinuity and the moment bounds. Thus the quotient converges
to the Gaussian one. Density of Hermite polynomials in $H^1(\gamma_k)$
gives the reverse limit inequality.

\subsection{The integrated correlation}
By duality for distance to a subspace, $L_\gamma(U)$ is the supremum of
$\int fU\,d\gamma_k$ over $|f|\le1$ with $\int xf\,d\gamma_k=0$.
Use $f_j$ for orthogonal projection onto Hermite degree $j$ and write
$m_j=\|f_j\|_2^2$. Expanding in orthogonal chaoses and taking the supremum
in $U$, just as in \eqref{dual}, gives
\begin{equation}\label{dualgauss}
 \frac1{2\kappa}=\sup_{k\ge1,\ |f|\le1,\ f_1=0}
 \sum_{j\ge2}\frac{m_j}{j-1}.
\end{equation}
Indeed, the energy of $U$ is $\sum_{j\ge2}(j-1)\|U_j\|_2^2$.
For each fixed $k$ the admissible set is weak-star compact in
$L^\infty(\gamma_k)$. The objective is convex and weak-star continuous
there, since truncating the series at $J$ leaves a tail at most $1/J$,
and each projection has finite rank with integrable basis functions.
By Krein--Milman the supremum can be taken over the extreme points.
Such a point is sign-valued. Otherwise on a positive-measure set with
$|f|\le1-\eta$ one could perturb in both directions by a small nonzero
linear combination of $k+1$ disjoint indicators satisfying the $k$
moment constraints.

Write $f=2\1_G-1$, set $Y_r=rX+\sqrt{1-r^2}W$, and recall the Hermite identity
\[
 4\big(\operatorname{Stab}_r(G)-\gamma_k(G)^2\big)
 =\operatorname{Cov}(f(X),f(Y_r))=\sum_{j\ge2}r^j m_j .
\]
The last series starts at degree two because $f_1=0$.
Termwise integration with weight $r^{-2}$ proves \eqref{noise} with
$K_\gamma=\kappa$.

\subsection{A radial sequence}
Take $f=\operatorname{sign}(|X|^2-k)$, an admissible even function.
For fixed $0<r<1$, the normalized squared radii
\[
 \left(\frac{|X|^2-k}{\sqrt{2k}},\frac{|Y_r|^2-k}{\sqrt{2k}}\right)
\]
converge jointly to standard normals of correlation $r^2$, by the
central limit theorem applied to pairs of squared coordinates.
The limiting covariance of the signs is $(2/\pi)\arcsin(r^2)$
by planar rotation invariance. The covariance divided by $r^2$ is at
most one by the Hermite expansion. Dominated convergence and integration
by parts give
\[
 \frac{1}{2K_\gamma}\ge\frac{2}{\pi}\int_0^1\frac{\arcsin(r^2)}{r^2}\,dr
 =4\Lambda/\pi-1 .
\]
This is the upper bound in \eqref{gamma}.

\subsection{The second chaos and the odd part}
Here and below $f$ is any admissible function in \eqref{dualgauss}.
Write $f_e$ and $f_o$ for the even and odd parts under $x\mapsto-x$,
$D_o=\|f_o\|_2^2$ and $c=\sqrt{2/\pi}$. The following estimate penalizes
the presence of odd modes in the term with the largest weight.

\begin{lemma}\label{second}
One has $\sqrt{m_2}\le c-3D_o^2/(8c)$.
\end{lemma}
\begin{proof}
Set $p=|f_e|$. The bound $|f_e|+|f_o|\le1$ gives $\E p\le1-D_o$.
If $Y$ has unit $L^2$ norm and belongs to the second chaos,
$\E fY=\E f_eY$ by evenness. For any $b>0$,
\[
 2b|Y|p\le Y^2-(|Y|-b)_+^2+b^2p .
\]
For $p=0,1$ this follows by completing the square, and the inequality
is affine in $p$. In finite dimension $Y$ is a centered quadratic form
$x^TAx-\operatorname{tr}A$ with $A$ symmetric and
$2\operatorname{tr}(A^2)=1$. Galatan's comparison
\cite[Theorem 1.2(i)]{G} for this homogeneous Wiener chaos gives
\[
 \E(|Y|-b)_+^2\ge\E(|Z|-b)_+^2
\]
for a standard real normal $Z$. Since the density of $|Z|$ is bounded
by $c$, $\E(b-|Z|)_+^2\le cb^3/3$. Consequently
\begin{align*}
 2b|\E fY|&\le 1-\E(|Z|-b)_+^2+b^2(1-D_o)\\
 &=2bc-b^2D_o+\E(b-|Z|)_+^2 .
\end{align*}
Divide by $2b$ and choose $b=3D_o/(2c)$, taking a limit from above
if $D_o=0$. Maximizing over $Y$ proves the assertion.
\end{proof}

\subsection{Using three correlated Gaussians}
The inequality $ab+bc-ac\le1$ on $[-1,1]^3$ follows by testing the
vertices. Apply it to the values of $f$ at
\[
 X\cos s-W\sin s,\qquad X,\qquad X\cos s+W\sin s ,
\]
where $X,W$ are independent standard Gaussian vectors. Put $x=\cos s$,
$y=2x^2-1$. The successive correlations are $x,x$ and the outer pair
has correlation $y$. Taking expectations and expanding in Hermite
polynomials gives
\[
 \sum_{j\ge0}(2x^j-y^j)m_j\le1,\qquad
 \sum_{j\ge2}b_jm_j\le1-\sum_{j\ge0}m_j ,
\]
where $b_j=2x^j-y^j-1$ and we used $b_0=m_1=0$.
Set $x=89/100$ and $\lambda=11/40$.
Direct rational substitution gives
\[
 \frac1{j-1}-\lambda b_j\le
 \begin{cases}
  a=0.9332& j=2,\\
  o=0.4421& j=3,\\
  e=0.2955& j\ge4 .
 \end{cases}
\]
It suffices to check through degree $50$, since
$1/50+\lambda<e$ and $0<y<x$. The factor $e>\lambda$ absorbs
the term $\lambda(1-\sum_jm_j)$. Use $m_3\le D_o$ and put
$w=a-e$, $B_*=o-e$. By Lemma~\ref{second},
\begin{align*}
 \sum_{j\ge2}\frac{m_j}{j-1}
 &\le e+B_*D_o+wm_2\\
 &\le e+\frac{2w}{\pi}+B_*D_o
        -w\big(3/4-9\pi D_o^2/128\big)D_o^2 .
\end{align*}
For $1/2\le D_o\le1$ the parenthesis exceeds $1/2$, and the last
two terms sum to at most zero since $B_*<w/4$.
For $D_o\le1/2$ the parenthesis exceeds $11/16$. Maximizing a quadratic
and using $\pi>3.14$ thus bounds the objective in both cases by
\[
 e+2w/\pi+4B_*^2/(11w)<0.71394 .
\]
This gives $K_\gamma>0.7003$ and completes the proof of
Theorem~\ref{glimit}.\hfill$\square$

\begin{remark}
The argument leaves open whether the radial sequence realizes the
limiting supremum in \eqref{noise}. Evenness removes all odd modes,
but the barycenter constraint only removes the first one.
\end{remark}

\section*{Computational verification}
The script \texttt{Local\_constants\_check.py} uses rational arithmetic
to verify the Hermite multipliers through degree $50$, the final estimate
for the Gaussian lower bound and the decimal approximation of the
radial upper bound in \eqref{gamma}.

\section*{Acknowledgements}
This work was supported in part by a grant of access to OpenAI models
through the \mbox{ChatGPT} for Academic Researchers program.

\end{document}